\documentclass[11pt,a4paper]{amsart}
\usepackage{etoolbox}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,amssymb,mathtools,xcolor}
\usepackage[margin=30mm,top=29mm,bottom=27mm,headheight=15pt]{geometry}
\definecolor{ink}{RGB}{22,66,94}
\usepackage[pdfcreator={},colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{hyp}{Standing hypotheses}
\numberwithin{equation}{section}
\newcommand{\BM}{\mathbb B}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cS}{\mathcal S}
\newcommand{\ve}{\varepsilon}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\CT}{CT}
\newcommand{\Vz}{V_{\bar 0}}
\newcommand{\Vo}{V_{\bar 1}}

\title[Baby Monster symmetry at $c=72$]{No Baby Monster Symmetry in Witten's\\ Extremal Superconformal Theory at $c=72$}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{}

\AtBeginEnvironment{tabular}{\small\setlength{\tabcolsep}{4pt}}
\ifdefined{/Producer()}\fi
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\begin{abstract}
The first coefficients of Witten's proposed extremal $N=1$ character at $c=72$ decompose into degrees of the Baby Monster. Under explicit unitary orbifold hypotheses we prove that every action of this group on a holomorphic theory with that character is trivial. Positivity in two twisted sectors bounds the traces of the involutions $2A$ and $2B$, contradicting a linear inequality satisfied by every possible representation at weight $7/2$. A Fricke identity explains the coefficients and places them in a classification of rational translates of two moonshine functions. Allowing extra weight-three superprimaries, we use centralizers of involutions and an exact character search to exclude every nontrivial action with at most $5374$ extra primaries. Four sets of numerical data pass the tests at $5375$ extra primaries. Their realization remains open.
\end{abstract}
\maketitle

\section{Introduction}

In his study of three-dimensional gravity \cite{Wit}, Witten defined extremal $N=1$ superconformal theories at central charge $c=12k^*$ and computed their partition functions. At $k^*=6$ the Neveu--Schwarz function, written in $x=e^{\pi i\tau}$, is
\begin{equation}\label{F6}
F_6=x^{-6}+x^{-3}+x^{-2}+x^{-1}+1+3724378\,x+1298410586\,x^2+\cdots .
\end{equation}
Let $r_1,r_2,\dots$ be the degrees $1$, $4371$, $96255$, $1139374$, \dots\ of the irreducible characters of the Baby Monster $\BM$. Witten noted that
\begin{equation}\label{witten}
\begin{aligned}
3724378&=7r_1+4r_2+3r_3+3r_4,\\
1298410586&=14r_1+16r_2+7r_3+8r_4+4r_6+3r_7+r_8+2r_9,
\end{aligned}
\end{equation}
and took this as a hint that the theory might have $\BM$ symmetry. He also pointed out that such decompositions are not unique. No theory with this partition function is known.

We write $E=L_0-3$ and let $s$ be the number of superprimaries of weight $3$, so that the constant term of the partition function is $t=1+s$. Extremality forbids nonvacuum superprimaries of weight below $3$. It leaves $s$ free, and \eqref{F6} is the case $s=0$. The difference of two such characters has no poles at either cusp of the theta group by the Ramond bound, so the other coefficients do not depend on $s$. In the same way $F_{k^*}$ is defined up to an additive constant.

\begin{theorem}\label{main}
Let $V$ be a holomorphic $N=1$ vertex operator superalgebra with $c=72$ and partition function $F_6$, satisfying the standing hypotheses of Section~\ref{setting}. Then every homomorphism from $\BM$ to the automorphism group of $V$ is trivial.
\end{theorem}

This excludes every decomposition of $3724378$. The final contradiction is
\[
3724378\le -15\,a(2A)+83\,a(2B)\le 3154664,
\]
where $a(g)$ is the trace of $g$ on the weight-$7/2$ space.

Our second result explains where \eqref{witten} comes from. Let
\begin{equation}\label{f2A}
f(\tau)=\Bigl(\tfrac{\eta(\tau)}{\eta(2\tau)}\Bigr)^{24}+24+2^{12}\Bigl(\tfrac{\eta(2\tau)}{\eta(\tau)}\Bigr)^{24}
=q^{-1}+4372q+96256q^2+1240002q^3+\cdots
\end{equation}
be the McKay--Thompson series of class $2A$ of the Monster, with $q=e^{2\pi i\tau}$, and put $T_3f(\tau)=f(3\tau)+\sum_{k=0}^{2}f\bigl(\tfrac{\tau+k}{3}\bigr)$.

\begin{theorem}\label{identity}
With $G=f+T_3f$ one has $F_6(\tau)=G(\tau/2)+G(\tau)+1$.
\end{theorem}

For instance $3724378=3\cdot1240002+4372$. The coefficients of $f$ are dimensions of virtual characters of the double cover $2.\BM$, so the appearance of Baby Monster degrees in $F_6$ is automatic. This is the analogue of Gannon's identity $F_4(\tau)=J(2\tau)+J(\tau/2)+1$, quoted in \cite{Wit}, which explains the appearance of Monster degrees at $k^*=4$. 

These two identities are not part of a longer list. Let $F_{k^*}$ be the extremal $N=1$ partition function at $c=12k^*$. For $h_0\in\{J,f\}$ let $\mathcal E(h_0)$ be the complex span of the constants and all functions $h(r\tau+s)$ with $h\in\C[h_0]$, $r\in\Q_{>0}$ and $s\in\Q$. This contains every expression formed from $h_0$ by Hecke operators and rescalings of $\tau$.

\begin{theorem}\label{two}
$F_{k^*}\in\mathcal E(J)$ if and only if $k^*=4$, and $F_{k^*}\in\mathcal E(f)$ if and only if $k^*\in\{4,6\}$.
\end{theorem}

This singles out precisely the two values where Witten highlighted Monster and Baby Monster degrees, within the stated class of rational translates. The criterion behind Theorem~\ref{two} also gives a closed formula for the Ramond ground-state count (Proposition~\ref{beta}).

Our last result allows extra threshold states at $c=72$.

\begin{theorem}\label{range}
Let $V$ be a holomorphic $N=1$ vertex operator superalgebra at $c=72$ satisfying the standing hypotheses of Section~\ref{setting}, with NS character $F_6+s$. If $1\le t=1+s\le5375$, then every action of $\BM$ on $V$ by automorphisms is trivial. Equivalently a nontrivial action requires at least $5375$ weight-three superprimaries.
\end{theorem}

Equivalently, the exclusion holds for $1\le t\le5375$. The first nontrivial ordinary degree is $4371$. Above this boundary the two weight-three representations must be varied independently. Theorem~\ref{range} uses exact finite enumeration. Theorem~\ref{main} is independent of that enumeration and of the centralizer arguments.

\subsection*{Relation to earlier work}
Gaiotto \cite{Gai} proved that no extremal theory at $c=48$, superconformal or not, has Monster symmetry. He used the same basic idea: a symmetry must have consistent twisted sectors for every group element, and these fail to exist for an involution. The present paper treats the superconformal case at $c=72$ with a different group. In place of a classification of low-weight twist fields and their operator products, the proof of Theorem~\ref{main} uses positivity at all three cusps of $X(2)$. No assumption is made on the anomaly of the symmetry.

There is independent evidence against the theory with $s=0$. It has a single Ramond ground state, so its index is $\pm1$. The divisibility conjecturally implied by topological modular forms, in the form used in \cite{Yos}, requires the index at $c=12n$ to be a multiple of $24/\gcd(24,n)$, which is $4$ here. More generally the index is congruent to $t$ modulo $2$, so that conjecture would exclude all odd $t$. Our results do not use it, and Theorem~\ref{range} covers the even values $t\le5375$ that it allows.

\section{Setting and twisted sectors}\label{setting}

\begin{hyp}
Throughout, $V=\Vz\oplus\Vo$ is a simple, unitary, holomorphic vertex operator superalgebra of CFT type with $c=72$, an $N=1$ superconformal vector, and standard spin-statistics. Let $\sigma$ be its parity automorphism. Automorphisms preserve the conformal vector and parity. For each nonidentity involution $g$ in the image of a putative Baby Monster action set $\cA=V^{\langle g,\sigma\rangle}$. We use the following orbifold hypotheses.
\begin{itemize}
\item[(H1)] $\Vz$ and $\cA$ are strongly rational with unitary modular tensor categories of global dimensions $4$ and $16$. Their vertex tensor structures have the usual ribbon twists and normalized categorical $S$ gives the analytic character transformation.
\item[(H2)] Simple $\cA$-modules are unitary as Virasoro modules. The parity-twisted and $g\sigma$-twisted modules obey the Ramond bound $L_0\ge3$. This last requirement follows, for example, from unitary superconformal actions with self-adjoint $G_0$.
\item[(H3)] We use the ordinary finite orbifold and extension correspondence. For the fixed-point inclusions here, eigenspaces of the extending algebra are distinct simple currents with the character-group fusion law. A stable simple module for an order-two extension splits over the fixed algebra into its two simple eigenspaces. Free simple-current orbits induce ordinary or twisted modules according to their monodromy, and restriction and induction agree with the vertex-algebra actions, also for the auxiliary order-two superextensions below.
\end{itemize}
\end{hyp}

These assumptions specify the framework of the exclusion. For the orbifold, tensor and extension results see \cite{CM,DRY,DNR1,DNR2,McR,CKL}. In particular the equivariantization result \cite[Theorem 4.17]{McR} has a vertex tensor category hypothesis. We do not infer unitarity of twisted supercurrents from rationality. For the strict case no auxiliary superextension is needed.

An automorphism group isomorphic to $\BM$ fixes the superconformal vector, because that vector spans the weight-$3/2$ space and $\BM$ is perfect. If $\BM$ acts nontrivially, it acts faithfully, and the kernel on $\Vz$ acts by scalars on the simple module $\Vo$, hence lies in $\langle\sigma\rangle$. We fix such an action and an involution $g\in\BM$. Write
\[
F_g(\tau)=\Tr_V(g\,x^{2E})=x^{-6}+x^{-3}+x^{-2}+x^{-1}+t_g+a(g)x+b(g)x^2+\cdots .
\]
The polar terms are traces on vacuum descendants, which $g$ fixes.

\subsection{The Ramond module}
We give a dimension-four argument for the even category (compare \cite{DNR1}). The unit and the fermion $\Vo$ have dimensions one and twists $1,-1$. All remaining simples have nontrivial monodromy with the fermion by the centralizer dimension formula. Their squared dimensions sum to two. The normalized Gauss sum is $e^{2\pi i c/8}=1$ by the modular relation with the character normalization. Equality in the triangle inequality forces all remaining twists to equal one. A single object of dimension $\sqrt2$ would have square $\one+\Vo$ and give Ising fusion. The modular indicator formula \cite{Bantay}
\[
\nu_X=\tfrac14\sum_{a,b}N_{ab}^{X}d_ad_b(\theta_a/\theta_b)^2
\]
would then give $\sqrt2$ for this self-dual simple, impossible. Thus there are two invertibles $R_+,R_-$, both of order two since $\theta_{X^2}=\theta_X^4$ excludes a square equal to the fermion. They are exchanged by the fermion and induce the unique irreducible ungraded Ramond module $R=R_+\oplus R_-$.

The $S$-transform of the vacuum supertrace is the character of $R$ by the two fermion rows of $S$. Its ground dimension is $t$. Indeed the untwined character is $S$-invariant and bounded at cusp $1$ by (H2). The untwined calculation after \eqref{W} uses only these facts and the vacuum principal part, independently of any lift of $g$.

\begin{lemma}\label{ramond}
Suppose $1\le t\le96255$. Then the action of $\BM$ on $V$ lifts to a linear action on $R$ which preserves $R_\pm$ and their invariant bilinear forms.
\end{lemma}
\begin{proof}
The two nonisomorphic even-algebra summands are exchanged by odd fields, so the ungraded commutant is scalar. Transport of $R$ therefore gives a projective action. The Schur multiplier of $\BM$ has order $2$. If the class were nontrivial, every $L_0$-eigenspace of $R$ would be a sum of faithful representations of $2.\BM$, of degree at least $96256$, contradicting $\dim R_{E=0}=t$. So the action is linear. The permutation of $\{R_+,R_-\}$, and the scalars by which the two invariant forms are multiplied, define characters of $\BM$, hence are trivial.
\end{proof}

We write $H_g(\tau)=\Tr_R(g\,x^{2E})$ for this action.

\subsection{Sectors}
The four joint eigenspaces of $(g,\sigma)$ on $V$ form a group $\cJ$ of simple currents of $\cA$. For $j\in\cJ$ let $r(j),p(j)\in\{\pm1\}$ be its $g$-eigenvalue and parity. Then $\theta_j=p(j)$, where $\theta=e^{2\pi iL_0}$ denotes the twist, and the mutual monodromies of elements of $\cJ$ are trivial. Since $|\cJ|^2=16$, $\cJ$ is its own centralizer. For a character $\psi$ of $\cJ$, the simple $\cA$-modules $X$ with monodromy $M(j,X)=\psi(j)$ form a \emph{sector}. The squares of quantum dimensions in each sector sum to $4$, and $\cJ$ permutes each sector transitively, since $X^*\otimes X'$ lies in the centralizer of $\cJ$ when $X,X'$ are in the same sector. Let $\cS_g$ and $\cS_{g\sigma}$ be the sectors with $\psi=r$ and $\psi=rp$. These are the $g$-twisted sectors with Neveu--Schwarz and Ramond moding respectively.

\begin{lemma}\label{sectors}
Assume $1\le t\le96255$. Each of $\cS_g,\cS_{g\sigma}$ consists of four simple currents. Moreover:
\begin{enumerate}
\item $F_g(S\tau)=\sum_{X\in\cS_g}\ch_X$ and $F_g(TS\tau)=\sum_{X\in\cS_{g\sigma}}\ch_X$, where $\ch_X=\Tr_Xx^{2E}$.
\item $H_g(S\tau)=\sum_{X\in\cS_g}\ve_X\ch_X$ with $\ve_X=\pm1$ and $\ve_{jX}=p(j)\ve_X$.
\item There is $\delta\in\{0,\tfrac12\}$ such that $L_0$ has eigenvalues in $\tfrac{\delta}{2}+\tfrac12\Z$ on all $X\in\cS_g$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each of $R_\pm$ is $g$-stable and splits into two eigenspaces of $g$, which are simple currents of $\cA$. Indeed induction back to $\Vz$ recovers a dimension-one object, so the summands have dimension one by the index-two dimension formula. They have monodromy $p(j)$ with $j\in\cJ$. By Lemma~\ref{ramond} the invariant form on $R_\pm$ is $g$-invariant, so each eigenspace is self-dual. Let $R_1$ be one of them. Then $R_1^2=\one$.

Let $X\in\cS_g$ and suppose $jX\cong X$. Comparing monodromies with $R_1$ gives $p(j)=1$. Comparing twists, $\theta_{jX}=\theta_j\,M(j,X)\,\theta_X=p(j)r(j)\theta_X$, so $r(j)=1$ as well. Hence $\cJ$ acts freely, $\cS_g$ has four elements, and each has quantum dimension $1$. The sector $\cS_{g\sigma}$ equals $R_1\otimes\cS_g$.

The entries of the $S$-matrix are $S_{jX}=\tfrac14M(j,X)d_X$. Since $F_g=\sum_jr(j)\ch_j$, orthogonality of characters of $\cJ$ gives the first formula. As $F_g(T\tau)=\Tr_V(g\sigma x^{2E})=\sum_jr(j)p(j)\ch_j$, the second follows in the same way. The four summands of $R$ are the $jR_1$, and $H_g=\pm\sum_jr(j)\ch_{jR_1}$. Summing over $j$ gives (2) with $\ve_X=\pm M(R_1,X)$.

For (3), $X^2$ has trivial monodromy with $\cJ$, so $X^2\in\cJ$. Also $M(R_1,X^2)=M(R_1^2,X)=1$, so $p(X^2)=1$ and $\theta_X^4=\theta_{X^2}=1$. Also $r(X^2)=M(X,X)^2=\theta_X^4=1$, whence $X^2=\one$. Thus $L_0\in\tfrac14\Z$ on $X$. Since $\theta_{jX}=\pm\theta_X$, the class modulo $\tfrac12$ is the same for all $X\in\cS_g$.
\end{proof}

For clarity, in either free orbit induction from one constituent gives the sum of all four. Every current acts nontrivially between the corresponding summands by associativity with its inverse. Consequently the induced module is irreducible even without its grading, its endomorphisms are scalars, and induction from another member gives an isomorphic ungraded module. The unique orbit in each monodromy sector gives uniqueness under transport by the centralizer. Since the supercurrent is $g$-even and odd, its modes are NS on the $r$ orbit and Ramond on the $rp$ orbit. Thus (H2) applies at the third cusp.

We call $\delta$ the \emph{phase} of $g$; $\delta=0$ means that $g$ is anomaly-free in the relevant sense. Let $c_n$ be the dimension of the subspace of $\bigoplus_{X\in\cS_g}X$ with $2E=\delta-n$. It is the coefficient of $x^{\delta-n}$ in $F_g(S\tau)$.

\begin{lemma}\label{descend}
\begin{enumerate}
\item $c_n=0$ for $n>6$, and if $\delta=0$ then $c_6=0$.
\item $c_n\ge c_{n+1}$ for $1\le n\le5$.
\item If $\delta=0$ and $c_5=0$, then $c_1\ge2c_4$ and $c_3\geq c_4$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Virasoro unitarity $L_0\ge0$, so $E\ge-3$. Suppose $\delta=0$ and $0\ne v\in X$ has weight $0$. Then $\|L_{-1}v\|^2=0$, so $v$ is vacuum-like. Indeed $Y_X(a,z)v$ has no negative powers by the translation relation and lower truncation. Its constant coefficient gives the nonzero module map $\cA\to X$ by associativity, hence $X\cong\cA$. But $\cA\notin\cS_g$ because $g\ne1$.

On vectors of weight $h>0$ in an NS sector, $G_{-1/2}$ is injective, since $G_{-1/2}^2=L_{-1}$ and $\|L_{-1}v\|^2=2h\|v\|^2+\|L_1v\|^2$. This gives (2); for $\delta=0$ use $c_6=0$.

In (3), a vector $v$ of weight $1$ is a superprimary. The vectors $G_{-3/2}v$ and $L_{-1}G_{-1/2}v$ have weight $5/2$ and images under $G_{3/2}$ and $G_{1/2}L_1$ given by the matrix $\left(\begin{smallmatrix}50&4\\4&6\end{smallmatrix}\right)$ times $v$, by the NS relations. Its determinant is $284$, so these maps from two copies of the weight-one space are jointly injective. So $c_1\ge2c_4$. The bound $c_3\ge c_4$ is part of (2).
\end{proof}

\section{Twined characters}

Let $\lambda=\theta_2^4/\theta_3^4$, $U=1-\lambda=\theta_4^4/\theta_3^4$ and $y=16/\lambda$. The function $\lambda$ is a coordinate on $X(2)$ with values $0,1,\infty$ at the cusps $\infty,0,1$, and $\lambda(S\tau)=U(\tau)$. By Lemma~\ref{sectors}, $F_g$ has multiplier $1$ under $T^2$ and $e^{2\pi i\delta}$ under $ST^2S$, and it is bounded at the cusp $1$.

\begin{lemma}\label{half}
If $\delta=\tfrac12$, then $t_g=40+4\sum_{n=1}^{6}\sigma_1(2n-1)c_n$, where $\sigma_1$ is the sum of divisors. In particular $t_g\ge40$.
\end{lemma}
\begin{proof}
The form $\omega=F_g\,U^{-1/2}\,d\lambda/\lambda$ is single valued on $X(2)$ and holomorphic away from the cusps. At $\lambda=\infty$ it is $O(\lambda^{-3/2})\,d\lambda$, so it has no residue there. From $d\lambda/\lambda=\theta_4^4\,dx/x$, its residue at the cusp $\infty$ is $\CT_x(F_g\,\theta_3^2\theta_4^2)$, and at the cusp $0$ it is $-\CT_x(F_g(S\tau)\,\theta_2^2\theta_3^2)$. Now
\[
\theta_3^2\theta_4^2=\theta_4(2\tau)^4=1-8x^2+24x^4-32x^6+\cdots,\qquad
\theta_2^2\theta_3^2=4\sum_{n\ge0}\sigma_1(2n+1)\,x^{n+1/2}.
\]
The residue theorem gives $t_g-8-32=4\sum_n\sigma_1(2n-1)c_n$.
\end{proof}

For $m\ge1$ let $P_m$ be the polynomial with $P_m(y)=x^{-m}+O(x)$. For example $P_1=y-8$, $P_2=y^2-16y+24$ and $P_3=y^3-24y^2+132y-32$. One has $P_m(16)=8,24,32,24,48,96$ for $m=1,\dots,6$. Since $y(\tau+1)=16-y(\tau)$, also $P_m(0)=(-1)^mP_m(16)$.

\begin{lemma}\label{zero}
If $\delta=0$, then
\begin{equation}\label{explicit}
F_g=\sum_{m\in\{6,3,2,1\}}P_m(y)+t_g+\sum_{n=1}^{5}c_n\bigl(P_n(16/U)-P_n(16)\bigr).
\end{equation}
Consequently
\begin{align}
a(g)&=-166+256c_1+4096c_2+33792c_3+196608c_4+919040c_5,\label{a}\\
W_g:=\lim_{\tau\to i\infty}F_g(TS\tau)&=t_g+80-16c_1-64c_3-96c_5\ \ge0.\label{W}
\end{align}
If $c_4=c_5=0$, then also
\begin{align}
b(g)&=33882+2048(c_1+48c_2+900c_3),\label{b}\\
c_0&=t_g+160-8c_1-24c_2-32c_3,\label{c0}
\end{align}
where $c_0$ is the dimension of the $E=0$ subspace of $\bigoplus_{X\in\cS_g}X$.
\end{lemma}
\begin{proof}
Under $S$, $y$ and $16/U$ are exchanged. So both sides of \eqref{explicit} are functions on $X(2)$ with the same principal parts at the cusps $\infty$ and $0$ and the same constant term at $\infty$, and both are bounded at the cusp $1$. They agree. The coefficient formulas follow by expanding $16/U=16+256x+2048x^2+\cdots$. At the cusp $1$ we have $y=0$ and $16/U=0$, so the value is $\sum_mP_m(0)+t_g+\sum_nc_n(P_n(0)-P_n(16))$, which gives \eqref{W}. It is nonnegative because it is the dimension of the $E=0$ subspace of $\bigoplus_{X\in\cS_{g\sigma}}X$.
\end{proof}

The same formula holds for $g=1$, where the twisted sector is $V$ itself and $c_1=c_2=c_3=c_6=1$, with a term $n=6$ included in \eqref{explicit}. This reproduces $3724378$ and $1298410586$. At the cusp $1$ it gives $80+t-16-64=t$, which is the dimension of $R_{E=0}$.

The inequality \eqref{W} is the main tool. It bounds the number of half-integral-weight twist fields from above.

\section{\texorpdfstring{Proof of Theorem~\ref{main}}{Proof of Theorem 1.1}}

Here $t=1$, and the weight-$3$ space is spanned by $L_{-3}\one$, so $t_g=1$ for every $g$.

\begin{proposition}\label{strictbound}
If $s=0$, every involution $g\in\BM$ satisfies $-166\le a(g)\le37978$.
\end{proposition}
\begin{proof}
By Lemma~\ref{half}, $\delta=0$. Then \eqref{W} reads
\begin{equation}\label{strictW}
16c_1+64c_3+96c_5\le81 .
\end{equation}
Hence $c_5=0$ and $c_3\le1$. If $c_4\ge1$, Lemma~\ref{descend}(3) gives $c_1\ge2$ and $c_3\ge1$, and the left side is at least $96$. So $c_4=0$. By Lemma~\ref{descend}, $c_1\ge c_2\ge c_3$.

If $c_3=1$, then \eqref{strictW} forces $c_1=1$, hence $c_2=1$, and \eqref{a} gives $a(g)=-166+256+4096+33792=37978$. If $c_3=0$, then $c_2\le c_1\le5$ and $a(g)\le-166+5\cdot256+5\cdot4096=21594$. The lower bound is clear from \eqref{a}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose $\BM$ acts nontrivially. The weight-$7/2$ space has dimension $3724378$, less than the fifth degree $9458750$ of $\BM$. So it is a sum of irreducibles of the first four degrees. Each of these satisfies $\chi(1)\le-15\chi(2A)+83\chi(2B)$:
\begin{center}
\begin{tabular}{rrrr}
\toprule
$\chi(1)$&$\chi(2A)$&$\chi(2B)$&$-15\chi(2A)+83\chi(2B)$\\
\midrule
$1$&$1$&$1$&$68$\\
$4371$&$-493$&$275$&$30220$\\
$96255$&$4863$&$2047$&$96956$\\
$1139374$&$-26962$&$8878$&$1141304$\\
\bottomrule
\end{tabular}
\end{center}
Adding these inequalities over the constituents and using Proposition~\ref{strictbound},
\[
3724378\le-15\,a(2A)+83\,a(2B)\le15\cdot166+83\cdot37978=3154664,
\]
a contradiction.
\end{proof}

\begin{remark}
Only the coefficient of $x$, the two classes $2A,2B$, and positivity are used. No operator products enter.
\end{remark}

\section{\texorpdfstring{The origin of Witten's decompositions}{The origin of Witten's decompositions}}

\begin{proof}[Proof of Theorem~\ref{identity}]
The function $f$ is invariant under $\Gamma_0(2)$ and the Fricke involution $w\mapsto-1/2w$, and has its only pole, up to equivalence, at $i\infty$. Since $3$ is coprime to $2$, the determinant-three cosets defining $T_3$ are permuted by $\Gamma_0(2)$ and by Fricke conjugation. Thus $T_3$ preserves these properties. So $G=q^{-3}+q^{-1}+O(q)$ is $\Gamma_0(2)^+$-invariant. Put $K(\tau)=G(\tau/2)+G(\tau)+1$. Clearly $K(\tau+2)=K(\tau)$. Taking $w=\tau/2$ and $w=\tau$ in $G(-1/2w)=G(w)$ shows that $S$ exchanges $G(\tau/2)$ and $G(\tau)$. Hence $K$ is invariant under the theta group $\Gamma_\theta=\langle S,T^2\rangle$, with expansion $x^{-6}+x^{-3}+x^{-2}+x^{-1}+1+O(x)$ at $i\infty$.

At the other cusp of $\Gamma_\theta$ we compute $K(1-1/\tau)$. First, $G(1-1/\tau)=G(-1/\tau)=G(\tau/2)$. Second, with $w=\frac{\tau-1}{2\tau}$ we have $-\frac1{2w}=-1-\frac1{\tau-1}$, so $G(w)=G\bigl(-\tfrac1{\tau-1}\bigr)=G\bigl(\tfrac{\tau-1}{2}\bigr)$. Therefore
\begin{equation}\label{otherCusp}
K(1-1/\tau)=G\bigl(\tfrac{\tau}{2}\bigr)+G\bigl(\tfrac{\tau-1}{2}\bigr)+1 .
\end{equation}
The odd powers of $x$ cancel, and with them all polar terms. Thus $K$ is bounded at this cusp. The same is true of $F_6$, which is also $\Gamma_\theta$-invariant with the same polar part and constant term. So $F_6=K$.
\end{proof}

Equation~\eqref{otherCusp} also gives the Ramond character $1+2589372416\,q+\cdots$.

\subsection{Twined versions}
Let $z$ generate the center of $2.\BM$, the centralizer of a $2A$ involution in the Monster. The coefficient of $q^n$ in $f$ is the trace of $z$ on a graded piece of the moonshine module, hence a difference of characters of $2.\BM$. For example $4372=2+4371+96255-96256$, where the last term is the degree of a faithful character of $2.\BM$. For a finite comparison at order three, define two formal inputs $h$ by taking
\[
u=\prod_{d\mid6}\eta(d\tau)^{e_d},\qquad h=u+k/u-\CT_q(u+k/u).
\]
Use $e=(6,-6,6,-6)$ and $k=64$ for $3A$, and $e=(-3,3,9,-9)$ and $k=-8$ for $3B$, in the order $1,2,3,6$. Replace $G$ by $h+f(3\tau)+\sum_{b=0}^2h((\tau+b)/3)$. The resulting coefficients of $x$ and $x^2$ are $(4372,100628)$ and $(-83,-379)$. These are exactly the traces of \eqref{witten}:
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
&$2A$&$2B$&$2C$&$2D$&$3A$&$3B$\\
\midrule
first sum in \eqref{witten}&$-68262$&$33882$&$2450$&$-166$&$4372$&$-83$\\
second sum&$-3409062$&$1866842$&$-12894$&$12634$&$100628$&$-379$\\
\bottomrule
\end{tabular}
\end{center}
This agreement at two coefficients makes no assertion of an actual twisted module. At $2A$ the entry $-68262$ already violates Proposition~\ref{strictbound}.

\subsection{Two exceptional central charges}
Let $\Gamma_\theta=\langle S,T^2\rangle$. The function $F_{k^*}$ is $\Gamma_\theta$-invariant, holomorphic on the upper half-plane, bounded at the cusp $1$, and has polar part $\sum_np_nx^{-n}$ with
\begin{equation}\label{vac}
p_n=v_{k^*-n},\qquad \sum_{i\ge0}v_ix^i=\prod_{n\ge2}\frac{1+x^{2n-1}}{1-x^{2n}}=1+x^3+x^4+x^5+x^6+2x^7+\cdots .
\end{equation}
These conditions determine it up to a constant.

\begin{theorem}\label{criterion}
Let $F$ be $\Gamma_\theta$-invariant, holomorphic on the upper half-plane and bounded at the cusp $1$, with polar part $\sum_{n\ge1}p_nx^{-n}$ at $i\infty$.
\begin{enumerate}
\item $F\in\mathcal E(f)$ if and only if $p_m=\sum_{j\ge1}p_{2^jm}$ for every odd $m$.
\item $F\in\mathcal E(J)$ if and only if $p_m=\sum_{j\ge1}p_{4^jm}$ and $\sum_{j\ge0}p_{2\cdot4^jm}=0$ for every odd $m$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $J_n$ and $f_n$ be the polynomials in $J$ and $f$ of the form $q^{-n}+O(q)$. Since $SL_2(\Z)$ and $\Gamma_0(2)^+$ act transitively on $\mathbb P^1(\Q)$, the spaces $\mathcal E(J)$ and $\mathcal E(f)$ are stable under $GL_2^+(\Q)$. Averaging over $\Gamma_\theta$ modulo a congruence subgroup that fixes all terms, we see that the $\Gamma_\theta$-invariants in $\mathcal E(h_0)$ are spanned by the sums of $h|\alpha$ over $\Gamma_\theta$-orbits, for $h\in\C[h_0]$ and $\alpha\in GL_2^+(\Q)$.

We give details of the orbit reduction. Up to rational homothety the rows of a rational matrix give a lattice. Left multiplication by $SL_2(\Z)$ changes its oriented basis. For $\Gamma_0(2)$ one also marks the index-two sublattice generated by twice the first row and the second. Fricke interchanges the two homothety classes. Thus the parameter sets for translates of $J$ and $f$ are respectively vertices and unoriented edges in the $2$-adic lattice tree, together with a vertex at every odd prime, standard almost everywhere. This is a parametrization before possible functional relations. Local lattices glue by intersection in $\Q^2$, after rescaling at finitely many primes.

At $2$ the image of $\Gamma_\theta$ fixes the two ends $v_0,v_1$ of the edge $e_0$ corresponding to $\tau,(\tau+1)/2$. Its closure is the full determinant-one subgroup fixing both ends, by surjectivity of reduction of $SL_2(\Z)$ modulo every integer. The Chinese remainder theorem gives independent full determinant-one actions at the odd primes. These assertions suffice on any finite set of balls. At an odd prime the orbits are spheres, by the elementary divisor theorem. At $2$ each side has one orbit at each distance, since the stabilizer of a vertex acts transitively on primitive lines modulo $2^n$, and specifying the first edge specifies the reduction modulo two. The same applies to edges by their farther endpoint.

An odd-prime sphere sum at the standard vertex or edge is invariant under its original group, by permutation of the sphere. It is holomorphic in the upper half-plane and meromorphic at the unique cusp of the corresponding quotient, hence polynomial in $J$ or $f$. For a different local position at $2$ translate this sum by a matrix of determinant a power of two, standard at odd primes. This eliminates all odd-prime data. At $2$ the vertex adjacency sum and the sum over the four other edges meeting an edge preserve the respective polynomial spaces by the same argument.

\emph{Edges.} Put $A(h)=h\bigl(\frac{\tau+1}2\bigr)$, the term at $e_0$, and $B(h)=h(\tau)+h(\tau/2)$, the sum over the other two edges at $v_0$. Summing over the four edges adjacent to a given edge defines an operator on $\C[f]$. At the central edge its sum is the sum of the two first layers, so either first layer determines the other. Applying adjacency to a layer on one side counts each next edge once, with only siblings and parents left over. Induction thus expresses every orbit sum through $A(h)$ and $B(h)$ with $h\in\C[f]$. So an invariant element of $\mathcal E(f)$ has the form $F=\mathrm{const}+\sum_n\bigl(a_nA(f_n)+b_nB(f_n)\bigr)$. Replacing $\tau$ by $1-1/\tau$ takes $A(h)$ to $h(\tau)$ and $B(h)$ to $h(\frac\tau2)+h(\frac{\tau-1}2)$. The polar parts at $i\infty$ and at the cusp $1$ are therefore
\[
\sum_n\bigl((-1)^na_nx^{-n}+b_n(x^{-n}+x^{-2n})\bigr),\qquad
\sum_n\bigl(a_nx^{-2n}+b_n(1+(-1)^n)x^{-n}\bigr).
\]
Boundedness at the cusp $1$ means $a_n=-2b_{2n}$ for all $n$. Then $p_n=b_n+b_{n/2}-2(-1)^nb_{2n}$, where $b_{n/2}=0$ for odd $n$. For odd $m$ this gives
\[
\sum_{j\ge1}p_{2^jm}=b_m+2\sum_{j\ge1}b_{2^jm}-2\sum_{j\ge2}b_{2^jm}=b_m+2b_{2m}=p_m .
\]
Conversely, polar parts satisfying the condition in (1) are spanned by $x^{-2n}-(-1)^nx^{-n}$, $n\ge1$. For odd $n$ this is the polar part of $B(f_n)$, which is bounded at the cusp $1$. For even $n$ it is that of $B(f_n)-2J_{n/2}(\tau)$, which is also bounded there. Finally $\C[J]\subset\mathcal E(f)$, since $f_n(\tau)+f_n(\frac\tau2)+f_n(\frac{\tau+1}2)$ is a polynomial in $J$ with polar part $q^{-n}$ for odd $n$, and $q^{-n}+2q^{-n/2}$ for even $n$.

\emph{Vertices.} In the same way, using $T_2$, the invariants in $\mathcal E(J)$ are $F=\mathrm{const}+\sum_n\bigl(\alpha_nJ_n(\tau)+\beta_nJ_n(\frac{\tau+1}2)\bigr)$. The second function goes to $J_n(2\tau)$ under $\tau\mapsto1-1/\tau$. So the polar parts are $\sum_n(\alpha_nx^{-2n}+(-1)^n\beta_nx^{-n})$ and $\sum_n(\alpha_nx^{-2n}+\beta_nx^{-4n})$. Boundedness at the cusp $1$ gives $\alpha_n=0$ for odd $n$ and $\alpha_{2n}=-\beta_n$. Hence $p_n=(-1)^n\beta_n-\beta_{n/4}$, with $\beta_{n/4}=0$ if $4\nmid n$. This system has a finitely supported solution $\beta$ exactly when (2) holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}]
By \eqref{vac}, $v_0=1$, $v_1=v_2=0$ and $v_i\ge1$ for $i\ge3$. Note that $\mathcal E(J)\subset\mathcal E(f)$. If $k^*$ is odd, condition (1) fails for $m=k^*$, since $p_{k^*}=1$ and $p_n=0$ for $n>k^*$. If $k^*\ge8$ is even, it fails for $m=k^*-3$, since $p_m=v_3=1$ and $2m>k^*$. For $k^*=2$ the only nonzero coefficient is $p_2=1$, and (1) fails for $m=1$.

For $k^*=4$ the nonzero coefficients are $p_4=p_1=1$, and both conditions hold. For $k^*=6$ they are $p_6=p_3=p_2=p_1=1$. Then (1) holds, as $p_1=p_2+p_4$, $p_3=p_6$ and $p_5=0$. Condition (2) fails for $m=3$.
\end{proof}

There is no such restriction for the Monster class $2B$. Its series $T_{2B}=(\eta(\tau)/\eta(2\tau))^{24}+24$ satisfies $-T_{2B}\bigl(\frac{\tau+1}2\bigr)=x^{-1}+276x+2048x^2+\cdots$, which is a Hauptmodul of $\Gamma_\theta$. So every $F_{k^*}$ is a polynomial in it. This is the function of the $c=12$ theory with Conway group symmetry.

The quantities in Theorem~\ref{criterion}(1) also control the Ramond sector. By \cite{Wit}, $(-1)^{k^*}$ times the value of $F_{k^*}$ at the cusp $1$ is the number of Ramond ground states of a theory with this partition function.

\begin{proposition}\label{beta}
Let $F$ be as in Theorem~\ref{criterion}, with constant term $p_0$. Its value at the cusp $1$ is
\[
p_0-24\sum_{m\ \mathrm{odd}}\sigma_1(m)\Bigl(p_m-\sum_{j\ge1}p_{2^jm}\Bigr).
\]
For the extremal functions normalized by $p_0=v_{k^*}$, that is, with no superprimary at the threshold, it is the coefficient of $x^{k^*}$ in
\[
\bigl(2\theta_4^4-\theta_3^4\bigr)\prod_{n\ge2}\frac{1+x^{2n-1}}{1-x^{2n}} .
\]
\end{proposition}
\begin{proof}
The functions $\varphi_n=P_n(y)+P_n(16/U)-P_n(16)$ are $\Gamma_\theta$-invariant with polar part $x^{-n}$ and no constant term, so $F=p_0+\sum_np_n\varphi_n$. At the cusp $1$, $\varphi_n$ takes the value $2P_n(0)-P_n(16)$. The generating function $\sum_{n\ge0}P_n(w)x^n=-\frac{x\,dy/dx}{y-w}$, with $P_0=1$, equals $\theta_4^4$ at $w=0$ and $\theta_3^4$ at $w=16$. So $2P_n(0)-P_n(16)=(2(-1)^n-1)r_4(n)$, where $r_4$ counts representations by four squares. By Jacobi's theorem this is $-24\sigma_1(n)$ for odd $n$ and $24\sigma_1(m)$ for $n=2^jm$ with $m$ odd and $j\ge1$.
\end{proof}

For $k^*=1,\dots,10$ the second formula gives $-24$, $24$, $-95$, $1$, $-143$, $1$, $-262$, $-213$, $-453$, $-261$. Up to the sign $(-1)^{k^*}$ these are the entries of Table~1 in \cite{Wit}. The value $1$ at $k^*=4$ and $6$, the single Ramond ground state on which Witten remarked, is thus another consequence of membership in $\mathcal E(f)$. The formula also shows that the number of Ramond ground states is congruent to $v_{k^*}+s$ modulo $2$, where $s$ is the number of superprimaries at the threshold. Under the divisibility conjecture used in \cite{Yos}, it follows that $s\equiv v_{k^*}\pmod 2$ whenever $8\nmid k^*$.

\section{\texorpdfstring{Extra states at the threshold: Theorem~\ref{range}}{Extra states at the threshold: Theorem 1.4}}

Assume now $1\le t\le5375$ and a nontrivial action of $\BM$. Put $\Delta_g=4371-\chi_{4371}(g)$. Each threshold representation contains at most one copy of the first nontrivial irreducible. Denote its multiplicity on $V_3$ by $d$ and on $R_{E=0}$ by $r_0$. Thus
\[
t_g=t-d\Delta_g,\qquad R_g:=\CT_x H_g=t-r_0\Delta_g,\qquad
t\ge\max(1+4371d,4371r_0).
\]
The extra one in the first bound is the fixed vacuum descendant.

Let $m=(m_0,m_1,\dots)$ and $n=(n_0,n_1,\dots)$ be the multiplicities of the irreducibles of $\BM$, ordered by degree, in weights $7/2$ and $4$. The vacuum module contributes $2$ and $3$ invariant states in these weights, the weight-three superprimaries contribute a copy of their module at weight $7/2$, and $G_{-1/2}$ maps weight $7/2$ injectively to weight $4$. The vacuum module alone has a one-dimensional cokernel for this last injection, so
\begin{equation}\label{desc}
m_0\ge t+1-4371d,\quad m_1\ge d,\qquad n\ge m+(1,0,0,\dots)\ \text{ componentwise.}
\end{equation}

\subsection{Half phase}
\begin{lemma}\label{even}
If $\delta=\tfrac12$, all $c_n$ are even, and $g$ is in class $2C$.
\end{lemma}
\begin{proof}
Let $X\in\cS_g$. As in Lemma~\ref{sectors}, $X^2\in\cJ$ has $p=1$ and twist $\theta_X^4=1$, and $r(X^2)=M(X,X)^2=(\theta_{X^2}\theta_X^{-2})^2=1$. So $X^2=\one$, with $\theta_X=\pm i$. Let $h$ be its lowest weight. A nondegenerate invariant pairing on a self-contragredient simple module is unique up to scalar. Its transpose is again invariant by the contragredient involution for the even algebra $\cA$. Write $\nu$ for its symmetry sign. The vacuum-channel intertwiner on two lowest vectors has leading coefficient the pairing up to a fixed nonzero scalar, times $z^{-2h}$. Under positive half-exchange the leading scalar is $\nu e^{-2\pi i h}$. On the other hand the partial ribbon trace of self-braiding is the twist. Since $X^2=\one$ and $d_X=1$, the braiding scalar is $\theta_X$. Hence $\nu=e^{4\pi i h}=-1$. Reversing the exchange inverts both phases and gives the same sign. This comparison uses the leading term directly, since \cite[Proposition 14.2]{vE} is stated for half-integer weights. Orthogonality of different $L_0$ grades now gives even dimension in every grade.

For the expansion, $F_g/\sqrt U$ is rational in $\lambda$ with poles of order at most six at $0,1$ and vanishes at infinity. Thus use the basis $\lambda^{-n},U^{-n}$ for $1\le n\le6$, with $\sqrt U=\theta_4^2/\theta_3^2$. Matching six polar powers at each cusp after multiplication by $\sqrt U$ is triangular at each pole and gives for $\delta=\tfrac12$,
\begin{align}
a(g)&=186+32c_1+1152c_2+12480c_3+84224c_4+434592c_5+1871232c_6,\label{halfa}\\
b(g)&=-34214+128c_1+16896c_2+459520c_3+6587392c_4+65144448c_5\notag\\
&\qquad+501794304c_6 .\label{halfab}
\end{align}
With all $c_n$ even, $a(g)\equiv58\pmod{64}$. On the other hand $3724378\equiv26\pmod{64}$, and for the first four irreducibles $\chi(1)-\chi(g)$ is divisible by $64$ when $g$ is in $2A$, $2B$ or $2D$.
\end{proof}

\subsection{Zero phase: weights below 2}
\begin{lemma}\label{ope}
Let $\delta=0$. Then $c_4=c_5=0$ and $c_3\le1$.
\end{lemma}
\begin{proof}
Let $X\in\cS_g$. Now $\theta_X=\pm1$, and the argument of Lemma~\ref{even} gives $X^2=\one$ and $M(X,X)=1$. So $\cA\oplus X$ is a simple vertex operator (super)algebra, an order-two simple current extension \cite{CKL}. Its weight is integral or half-integral according to $\theta_X$. The same exchange computation gives symmetry sign $+1$ here. The vacuum coefficient pairs lowest vectors nondegenerately by self-duality. Its normalization can be absorbed into the pairing. Recall that $\cA_0=\C\one$, $\cA_1=0$ and $\cA_2=\C T$.

\emph{Weight $\frac12$.} If $X_{1/2}\ne0$, choose $\psi\in X_{1/2}$ with $(\psi,\psi)\ne0$. It generates a free fermion, whose conformal vector lies in $\cA_2=\C T$. A nonzero conformal vector proportional to $T$ equals $T$, so $c=\frac12$, a contradiction. \emph{Weight $1$.} In the same way a vector in $X_1$ would generate a Heisenberg algebra, since $\cA_1=0$, and force $c=1$.

\emph{Weight $\frac32$.} For $\varphi,\varphi'\in X_{3/2}$, the singular part of $\varphi(z)\varphi'(0)$ is $(\varphi,\varphi')\bigl(z^{-3}+\tfrac{3}{c}Tz^{-1}\bigr)$, because $\cA_1=0$ and $\cA_2=\C T$. Indeed these vectors are Virasoro primary by the lower-weight exclusions. Applying $L_2$ to the weight-two term gives $3/2$ times the vacuum pairing, whereas $L_2T=(c/2)\one$. Suppose $(\varphi,\varphi)\neq0$ and $(\varphi,\varphi')=0$ with $\varphi'\ne0$. Then the modes of $\varphi$ and $\varphi'$ anticommute, so the modes of $T$, which are generated by those of $\varphi$, commute with $\varphi'$. This contradicts $L_0\varphi'=\frac32\varphi'$. Hence $\dim X_{3/2}\le1$.

Now suppose $0\ne\varphi\in X_{3/2}$, normalized so that it is an $N=1$ supercurrent for $T$. Let $Y=jX$ with $r(j)=-1$. Then $M(X,Y)=M(X,X)M(X,j)=-1$, so $\varphi$ has integral modes on $Y\oplus j$, and its zero mode maps $Y_h$ to $j_h$ and satisfies $\varphi_0^2=L_0-3$. Every state below weight three is a fixed vacuum descendant, so $j_h=0$ for $h<3$. This suffices to give $Y_h=0$ for $h<3$, with no assertion at equality. Only $X$ and $j_0X$ can contribute polar terms, where $r(j_0)=1$, $p(j_0)=-1$. The latter has integral weights, so $c_3=1$. Moreover $M(X,j_0X)=1$ and induction gives an NS module $j_0X\oplus j_0$ for $\cA\oplus X$. The new supercurrent maps $(j_0X)_2$ injectively to $(j_0)_{5/2}$ by its mode $-1/2$, whose square is $L_{-1}$. The target has dimension one. Monotonicity gives $c_2=1$.
\end{proof}

From now on write $(i,j,l)=(c_1,c_2,c_3)$ in zero phase, so that $i\ge j\ge l$ and $l\in\{0,1\}$.

\subsection{Counting superprimaries}
Up to level $3/2$ the NS descendant maps at positive weight are nondegenerate. At the last level the two-by-two matrix has diagonal $2h+48,2h(2h+1)$ and off-diagonal $4h$, with positive determinant. At the preceding two levels the scalar is $2h$. Applying the positive modes and inverting these matrices splits off descendants grade by grade, also equivariantly. Thus a superprimary of weight $h$ contributes $x^{2h-6}(1+x+x^2+2x^3+\cdots)$. Removing descendants from \eqref{c0}, the number of superprimaries of weight $3$ in $\bigoplus_{X\in\cS_g}X$ is
\begin{equation}\label{C}
C=t_g+160-9i-24j-33l\ \ge0 .
\end{equation}

The signs in Lemma~\ref{sectors}(2) give a parity-graded version. Let $u,v,w$ be the coefficients of $x^{-1},x^{-2},x^{-3}$ in $H_g(S\tau)$. The signs reverse under the odd supercurrent and are unchanged under the Virasoro modes. In zero phase the expansions at infinity and zero give invariance under $T$ and $ST^2S$, so $H_g$ is a function on $X_0(2)$, bounded at $i\infty$. With $D=2^{12}(\eta(2\tau)/\eta(\tau))^{24}=4096q+\cdots$ and $D(S\tau)=x^{-1}\prod_{k\ge1}(1+x^k)^{-24}$, we get
\begin{equation}\label{H}
H_g=R_g+uD+v(D^2+48D)+w(D^3+72D^2+900D).
\end{equation}
The constant term of $H_g(S\tau)$ is $R_g-24u-24v-96w$. Removing descendants, now with the signs $1-x+x^2-2x^3$, the signed number of superprimaries of weight $3$ is
\begin{equation}\label{signed}
\Pi=R_g-23u-24v-95w .
\end{equation}

\begin{lemma}\label{cone}
For $g$ in $2B$ with zero phase, $2048(u+48v+900w)\ge 1294686208\cdot\frac{392426}{347643114}$.
\end{lemma}
\begin{proof}
The space $R_{E=1}$ has dimension $2589372416$, and $G_0$ is a $\BM$-equivariant isomorphism between its even and odd parts. So each part is a representation of dimension $1294686208$ on which $g$ has trace $2048(u+48v+900w)$, by \eqref{H}. Its constituents are among the nine irreducibles in Table~\ref{chars}, the tenth degree being $1407126890$. For these, $\chi(2B)/\chi(1)$ is smallest for $\chi(1)=347643114$.
\end{proof}

\section{Centralizers and the character search}

\subsection{The operator on twisted primaries}
Let $z$ be a zero-phase involution and $T_z=\bigoplus_{X\in\cS_z}X$. Transport and the free-orbit argument of Section~\ref{setting} give a projective action of $C_{\BM}(z)$ on $T_z$ commuting with all modes of the fixed supercurrent. Let $\ve$ be the diagonal operator with the signs of Lemma~\ref{sectors}(2). It need not be the chosen lift of $z$.

\begin{lemma}\label{proj}
Suppose a subgroup containing $z$ acts after linearization, and write $U_z$ for the resulting involution. Denote its negative dimensions at weights $5/2$ and $2$ by $n_i,n_j$. If its negative space at $3/2$ vanishes, there is a common sign $\kappa=\pm1$ such that
\[
(u,v,w)=\kappa(i-2n_i,-j+2n_j,l),\qquad
C_-=(C+\kappa\Pi)/2,
\]
where $C_-$ counts negative weight-three NS superprimaries. In particular $|\Pi|\le C$.
\end{lemma}
\begin{proof}
On replacing $X$ by $jX$, the twist changes by $p(j)r(j)$ and $\ve$ by $p(j)$. Thus $e^{2\pi iL_0}\ve$ conjugates each field from $j$ by $r(j)$, implementing $z$. The ungraded commutant is scalar, and both operators square to one. Write $\ve=-\kappa e^{2\pi iL_0}U_z$. Taking the three polar traces gives the first identity. At weight three the sign is $-\kappa$, so $\Pi=-\kappa(C-2C_-)$. This uses the signed NS primary count, with no identification of Ramond indices.
\end{proof}

\subsection{Classes \texorpdfstring{$2B$}{2B} and \texorpdfstring{$2A$}{2A}}
The following bounds hold also for the boundary calculation at $t=5376$. Equations \eqref{W} and \eqref{C} imply
\[
l\le j\le i\le341,\qquad C\le5536.
\]
On a stable $i$-dimensional space taking determinants kills the projective multiplier class by $i$. On a finite 2-group restriction and transfer also kill it by the group order. Thus odd $i$ gives a linearization on any such subgroup.

For $2B$, \eqref{a} and Table~\ref{chars} give $i+4l\equiv5\pmod{16}$, since the first four degrees agree with their traces modulo $4096$. The extraspecial subgroup $2^{1+22}_+$ with center $\langle z\rangle$ therefore acts linearly. Its unique irreducible with negative central sign has degree $2048$ by character orthogonality. Hence $n_i=n_j=0$, the negative part at $3/2$ vanishes, and $C_-$ is a multiple of $2048$. Impose Lemma~\ref{cone} with the same $\kappa$.

For $2A$ use the perfect subgroup $K=2.{}^2E_6(2)$ with center $\langle z\rangle$ \cite{Atlas}. Assume $i$ odd. Transport permutes the four $\cA$-constituents, and this permutation is trivial since $K$ is perfect and $S_4$ solvable. Each constituent is self-contragredient. Fix its nondegenerate invariant form. Pullback by a projective lift $U_h$ again gives an invariant form since $h$ preserves $\cA$ and its conformal vector. By uniqueness it is scaled by $b_h$. If $U_hU_k=\alpha(h,k)U_{hk}$, then $b_hb_k=\alpha(h,k)^2 b_{hk}$. The class is killed by both two and $i$, hence vanishes. The only negative irreducible degree below $45696$ is $2432$ \cite{CTbl}. Therefore again the polar negative dimensions vanish, and $C_-$ is a multiple of $2432$. No such test is imposed for even $i$.

\subsection{The \texorpdfstring{$2D$}{2D} restriction}
\begin{proposition}\label{Dtest}
For $z$ of class $2D$ and odd $i$ one can linearize on a 2-subgroup containing $z$ so that each of $n_i,n_j,C_-$ lies in
\[
\mathcal D=256\Z_{\ge0}+1920\Z_{\ge0}.
\]
The negative part at weight $3/2$ vanishes.
\end{proposition}
\begin{proof}
Use the parabolic $M=Q.\mathrm{Sp}_8(2)$ with $|Q|=2^{25}$. By \cite[Table 4 and preceding paragraph]{RW}, the five $M$-orbits of involutions in $Q$ have sizes $255,120,136,73440,1101600$. The remaining nonidentity orbits have order-four elements and sizes $7833600,7833600,16711680$. The first three involution orbits fuse to $2B,2A,2D$. Choose $z$ in the third. The simple groups $\mathrm{Sp}_8(2)$ and $O_8^+(2)$ in ATLAS notation both have minimum proper subgroup index $120$, and the index-$136$ stabilizer in the former is $O_8^+(2).2$ \cite{CTbl}.

\emph{The centre.} The only powers of two among 1 plus subset sums of the lengths are $1,256,512,2^{25}$. Within each of the first three orbits, the set of $Q$-conjugacy classes is transitive under $\mathrm{Sp}_8(2)$. A noncentral class would have even size, giving fewer than 120 classes and hence just one, impossible since none of those lengths is a power of two. Thus all three orbits are central. If $Q$ were abelian, its elements of order dividing two would form a subgroup of size 1175552, impossible. Hence $Z=Z(Q)$ is elementary abelian of order 512. The quotient $Q/Z$ is elementary abelian of order $2^{16}$ since the preimage of its Frattini subgroup is a proper characteristic subgroup containing $Z$, and no intermediate order occurs.

\emph{Dual orbits.} The actions on $Z$ and its character group have the same orbit count by fixed-space dimensions and Burnside's lemma. For the restriction of the degree-4371 character to $Z$, the trivial multiplicity is 35. The remaining multiplicities sum to 4336 and their squares sum to 130816 by orthogonality.

Suppose the three nontrivial dual orbits have no singleton. Their lengths $a\le b\le c$ are divisors of 47377612800 at least 120 with sum 511. For multiplicities $x,y,w$, solve

\[
ax+by+cw=4336,\qquad ax^2+by^2+cw^2=130816.
\]

The only solution is $(120,136,255;1,31,0)$ by looping over ordered divisors and $0\le x,y\le33$, then determining $w$ from the linear equation. Odd multiplicities require a linear constituent of the 2-group above each such character. Including the trivial character this gives at least 257 characters trivial on $[Q,Q]$, impossible since $1\ne[Q,Q]\le Z$.

There is therefore an invariant nontrivial $\lambda$, with kernel $W$ of size 256, necessarily the identity and the 255 elements of class $2B$. Its multiplicity is 256 by Fourier inversion. The action on nonzero characters of $W$ is transitive by Burnside's lemma. Each such character has two lifts to $Z$ whose multiplicities sum to $(4371-275)/256=16$. Their squares must sum to $16^2$ in each pair since $130816-256^2=255\cdot16^2$. Thus the two remaining orbits have size 255 each, with multiplicities 16 and 0.

For $z$ in the 136-orbit, $\lambda(z)=-1$. Exactly 120 characters of the multiplicity-16 orbit are negative there since $(4371-19)/2=256+120\cdot16$. The other orbit has 135 negative characters by pairing lifts. Each negative set is transitive under the stabilizer of $z$. Indeed a stabilizer orbit of size $k$ on either 255-set satisfies $255\mid136k$ by counting incident pairs, so $k>2$. Its simple index-two subgroup must act nontrivially, forcing $k\ge120$. Neither set can split.

\emph{Degrees from squares.} For a central character $\kappa$ write $\kappa(x^2)=(-1)^{q_\kappa(xZ)}$. This quadratic form on $Q/Z$ has polar pairing given by the commutator. At rank $2r$ every irreducible over $\kappa$ has degree $2^r$. Indeed its character vanishes off the preimage of the radical by conjugation and has absolute value equal to its degree on that preimage by Schur's lemma. Apply character orthogonality. The sum of the quadratic signs is zero or $\pm2^{16-r}$, by squaring the sum and using orthogonality on the radical.

Call the sums on the three orbits $A,B,C$ in order of multiplicities $256,16,0$. Summing first over central characters counts elements squaring to one, hence

\[
65536+A+255(B+C)=1175552.
\]

If $A=65536$, multiplication by $\lambda$ preserves every quadratic sign, so $B=C$. Also $B$ vanishes or $|B|\ge4096$ since the degree divides 16. Enumerating the 19 possible signed sums including zero gives only $(256,4096,256)$. The degrees are therefore $256,16,256$. In particular $[Q,Q]=Z$, since otherwise a nontrivial central character trivial on the derived group would extend to a linear character.

\emph{Projective actions.} The determinant on the odd-dimensional subspace kills the multiplier class by an odd integer, and restriction to $Q$ kills it by a power of two via transfer. Choose a linearization on $Q$. Conjugating by a projective lift of any element of $C_M(z)$ differs from the expected action on $Q$ by a linear character of $Q$. This character is trivial on $Z=[Q,Q]$. Thus conjugation really permutes the central eigenspaces, and their dimensions are constant along the stabilizer orbits just computed. The three possible contributions are multiples of $256,120\cdot16,135\cdot256$, as claimed.

Apply this to the two weight spaces and to the primary subspace, all stable under $C_M(z)$. Since $l\le1$, the same argument excludes any negative part there.
\end{proof}

\subsection{Finite enumeration}
\begin{proof}[Proof of Theorem~\ref{range}]
There are $27992$ nonnegative vectors $m$ of dimension $3724378$. For each take both binary threshold multiplicities subject to \eqref{desc} and their dimension bounds. Compute the four traces $a(g)$. For each class keep the following possibilities.
\begin{itemize}
\item In zero phase set $q_g=(a(g)+166)/256$. Require $q_g$ a nonnegative integer. Loop over $l=0,1$ and $l\le j\le\lfloor q_g/17\rfloor$, setting $i=q_g-16j-132l$. Require $i\ge j$, $l=1\Rightarrow j=1$, \eqref{W}, \eqref{C} and the applicable centralizer tests above. Record $b(g)$ from \eqref{b}.
\item For $2C$ also allow half phase. By \eqref{halfa} two copies of the last term exceed the entire dimension, so $c_6=0$. Enumerate the remaining nonincreasing even counts by their positive contributions to \eqref{halfa}. Lemma~\ref{half} fixes $t_g$ exactly. Use \eqref{halfab} for $b(g)$.
\end{itemize}
Keep a bit set for each compatible integer $t$. Intersect the four sets before testing whether the tuple of traces $b(g)$ lifts to a common representation $n$ of dimension $1298410586$ satisfying \eqref{desc}.

Here are details of that test. Index the rows of Table~\ref{chars} from zero and keep just the dimension and involution columns, writing $v_k$ for each resulting vector. Then $v_5=v_4+v_2-4370v_0$. The last three multiplicities are bounded by $20,3,3$. For each such triple subtract its contribution and solve in $v_0,\ldots,v_4$ using the nonsingular rational matrix. A nonintegral solution cannot be repaired. For an integral solution $y$, restoring multiplicity $h$ on row five changes the first five entries by $(4370h,0,-h,0,-h)$. Thus $h=\min(y_2-m_2,y_4)$ is the best possible choice if nonnegative. Test all lower bounds. To accelerate this, clear denominators in the inverse matrix and use its second row modulo the gcd of the denominator and the three cleared tail contributions. Every lift satisfies this congruence.

The full test through $5375$ leaves $2964$ combinations after the congruence and none after the lift. Table~\ref{runs} records this and the boundary checks. All loops in \texttt{verify\_c72.py} use exact arithmetic.
\end{proof}

\begin{table}[ht]
\caption{Counts before and after lifting. Each row scans from $t=1$.}\label{runs}
\begin{tabular}{lrrr}
\toprule
Centralizer tests & Upper endpoint & Combinations & Records\\
\midrule
$2B$ &4370&638&0\\
$2B,2A$ &4480&986&3\\
$2B,2A,2D$ &5375&2964&0\\
$2B,2A,2D$ &5376&3840&4\\
\bottomrule
\end{tabular}
\end{table}

The first row omits $l=1\Rightarrow j=1$. Each record keeps the least compatible $t$ for a tuple, without counting individual lifts or sign choices. In the second row all three records have $t=4480$, $d=0$, $r_0=1$, and at $2D$ the data are $(245,j,0)$ with $j=94,60,8$. Proposition~\ref{Dtest} forces $n_i=n_j=0$. Thus
\[
C+\kappa\Pi=4480+160-32\cdot245+\kappa\,128=-3200+\kappa\,128<0.
\]
This also illustrates the importance of using $R_g$ and $t_g$ separately.

In the last row all four records start at $5376$. One has $(d,r_0)=(0,1)$, $m=(199678,410,18,0)$, and triples in class order $2A$ through $2D$ given by
\[
(185,1,1),\quad (133,77,0),\quad (63,40,0),\quad (205,39,0).
\]
These data certify only the limit of the displayed tests.

\begin{table}[ht]
\caption{Values of the irreducible characters of $\BM$ of degree below $1407126890$ \cite{Atlas,BMW,CTbl}.}\label{chars}
\begin{tabular}{rrrrrrr}
\toprule
degree&$2A$&$2B$&$2C$&$2D$&$3A$&$3B$\\
\midrule
$1$&$1$&$1$&$1$&$1$&$1$&$1$\\
$4371$&$-493$&$275$&$-53$&$19$&$78$&$-3$\\
$96255$&$4863$&$2047$&$103$&$255$&$351$&$27$\\
$1139374$&$-26962$&$8878$&$782$&$-338$&$1000$&$-53$\\
$9458750$&$118846$&$37950$&$3486$&$2110$&$2729$&$-25$\\
$9550635$&$119339$&$35627$&$-781$&$-2005$&$3003$&$6$\\
$63532485$&$-468027$&$134597$&$-4811$&$1989$&$8073$&$135$\\
$347643114$&$1511146$&$392426$&$1274$&$8938$&$16224$&$-219$\\
$356054375$&$-1901977$&$419175$&$-1377$&$3175$&$18227$&$-160$\\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}
The strict obstruction uses only the two involution traces at weight $7/2$ after the sector normalization. The extended range also uses the low-weight extension argument, the signed primary counts, the centralizer data and the weight-four character lift. Neither proof rules out the existence of a theory without the proposed action. For $s\ge5375$ these tests leave the general symmetry question open. The identity and translate criterion concern modular functions and require none of the orbifold hypotheses.

\subsection*{Scope of verification}
The twisted character normalization uses (H1) and (H3). The Ramond part of (H2) enters both the untwined ground count and the sign of the third-cusp constant. The polar descendant argument only needs Virasoro unitarity and the NS relations. The auxiliary supercurrent in Lemma~\ref{ope} is used algebraically. In particular, the proof of $l=1\Rightarrow j=1$ requires no positive Hermitian form for that new supercurrent.

The verifier checks truncated series identities, the strict trace inequality, the finite arithmetic of Proposition~\ref{Dtest}, and the search in Table~\ref{runs}. It tests the translate criterion on vacuum data through $k^*=200$. The proof for all $k^*$ is in Section 5. The program takes the ordinary character values, fusion counts and subgroup data as input. To reproduce the central degree tests in \cite{CTbl}, take the unique nonidentity central column of each of \texttt{2.B} and \texttt{2.2E6(2)}, retain the rows whose value there is minus their degree, and sort their distinct degrees. The first list starts at $96256$. The second starts at $2432,45696$. No finite calculation verifies the existence or unitarity of the twisted modules.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}